\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Best constants between mixing times and hitting times of reversible Markov chains},
 pdfauthor={Zackary Loevseth}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dbar}{\bar d}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{Best constants between mixing times and hitting times\\ of reversible Markov chains}
\author{Zackary Loevseth\\[2pt]
\small Independent researcher, Los Angeles, CA, USA}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We find the best constants in inequalities that bound the mixing times of finite
reversible Markov chains, at the usual levels, by mean hitting times: by the largest mean
hitting time $h$, by the largest mean hitting time from a stationary start, and by the largest
mean commute time.  Chains with two states are extremal from a certain time on, which we
determine for the total variation distance to equilibrium.  For example, this distance is at
most $\frac14$ from time $0.3548\ldots\,h$ on, and no smaller constant will do.  Rounded up to
integers, these bounds also hold for lazy chains in discrete time, for which the textbook bound
is $2h+1$.  We also treat Kemeny's constant $\tau_0$, the mean
time to hit a target drawn from the stationary distribution.  Aldous and Fill proved that the
variation threshold $\tau_1$ is at most $66\,\tau_0$ and asked whether $\tau_1\le\tau_0$.
Shmalo showed that this is false and that the best constant is at least
$t_4/4=1.0879\ldots$, where $t_4$ is the number that a sum of four independent standard
exponential variables exceeds with probability $1/e$.  V\'azquez Velasco proved that $t_4/4$ is
the best constant, and found the suprema of the total variation distance to equilibrium and of
the separation at time $x\tau_0$ over all chains with $n$ states, for all $x$ and $n$.  We
found these results independently and give a self-contained proof.  The theorems for continuous
time have also been proved in Lean.
\end{abstract}

\section{Introduction}

Let $Q$ be the generator of an irreducible continuous-time Markov chain on a
finite set $V$ with $n\ge2$ states, and let it be reversible with respect to its
stationary distribution $\pi$, that is, $\pi_xQ(x,y)=\pi_yQ(y,x)$.  Write
$P_t=e^{tQ}$, let $0=\lambda_1<\lambda_2\le\dots\le\lambda_n$ be the
eigenvalues of $-Q$, and let $H_y$ be the hitting time of the state $y$.  In this paper
\emph{chain} always means a chain of this kind.  We measure the distance from
equilibrium at time $t$ by the four quantities
\begin{align*}
 d(t)&=\max_x\norm{P_t(x,\cdot)-\pi},&
 s(t)&=\max_{x,y}\Bigl(1-\frac{P_t(x,y)}{\pi_y}\Bigr),\\
 \dbar(t)&=\max_{x,y}\norm{P_t(x,\cdot)-P_t(y,\cdot)},&
 u(t)&=\max_{x,y}\Bigl|\frac{P_t(x,y)}{\pi_y}-1\Bigr| .
\end{align*}
Here $\norm{\mu-\nu}=\max_{A}|\mu(A)-\nu(A)|$ is the total variation distance, $s$ is
called the separation, and $u$ is the uniform distance.  They satisfy
\begin{equation}\label{eq:dds}
 d(t)\le\dbar(t)\le s(t)\le u(t).
\end{equation}
The first inequality holds because $\pi$ is an average of the laws
$P_t(y,\cdot)$.  For the second, $P_t(x,\cdot)=(1-s(t))\pi+s(t)\nu_x$ for some
probability measure $\nu_x$, so $\norm{P_t(x,\cdot)-P_t(y,\cdot)}
=s(t)\norm{\nu_x-\nu_y}\le s(t)$.

We compare these quantities with four parameters given by mean hitting times:
\[
 \tau_0=\sum_{y\in V}\pi_y\,\E_xH_y,\quad
 M=\max_y\E_\pi H_y,\quad
 h=\max_{x,y}\E_xH_y,\quad
 T=\max_{x,y}\bigl(\E_xH_y+\E_yH_x\bigr).
\]
The number $\tau_0$, called Kemeny's constant, does not depend on the starting state $x$,
and by the eigentime identity \cite[(4.9)]{AF}
\begin{equation}\label{eq:tau0}
 \tau_0=\sum_{j=2}^n\frac1{\lambda_j}.
\end{equation}
Since $\tau_0=\sum_y\pi_y\,\E_\pi H_y$, we have $\tau_0\le M\le h\le T\le2h$.  Aldous
\cite{Ald} showed that mixing times of reversible chains can be described by hitting
times up to universal constants.  Table~\ref{tab} gives the best constants for the four
parameters above.  The first row is known.  In the next three rows the constants for $\tau_0$
follow from the results of V\'azquez Velasco \cite{VV}.  The upper bounds for $M$ follow from a
theorem of Hermon \cite{Her}.  As far as we know, the constants for $h$ and $T$ below the first row
are new.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{l@{\qquad}cccc}
\toprule
 &$\tau_0$&$M$&$h$&$T$\\
\midrule
$1/\lambda_2$&$1$&$1$&$1/2$&$1/4$\\
$\min\{t:d(t)\le\frac14\}$&$\ln4=1.3862\ldots$&$\ln2=0.6931\ldots$&$0.3548\ldots$&$0.2179\ldots$\\
$\min\{t:\dbar(t)\le\frac1e\}$&$1.0879\ldots$&$1$&$1/2$&$1/4$\\
$\min\{t:s(t)\le\frac1e\}$&$1.0879\ldots$&$1$&$1/2$&$1/4$\\
$\min\{t:u(t)\le\frac14\}$&none&$\ln4=1.3862\ldots$&$0.7178\ldots$&$0.4699\ldots$\\
\bottomrule
\end{tabular}
\caption{The smallest $C$ such that the quantity on the left is at most $C$ times the
parameter on top for every chain.}\label{tab}
\end{table}

\subsection{Kemeny's constant}

Aldous and Fill call $\tau_1=\min\{t:\dbar(t)\le1/e\}$ the variation threshold.
They prove that $\tau_1\le66\,\tau_0$ \cite[Lemma~4.15]{AF} and ask whether
$\tau_1\le\tau_0$ \cite[Open Problem~4.48(a)]{AF}.  Shmalo \cite{Shm} showed that
the answer is no.  To state the lower bound found there, let $E_1,E_2,\dots$ be
independent exponential variables with mean $1$, put
$\Gamma_k=E_1+\dots+E_k$, and for $x\ge0$ let
\begin{equation}\label{eq:S}
 S_k(x)=\P(\Gamma_k>kx)=e^{-kx}\sum_{j=0}^{k-1}\frac{(kx)^j}{j!}.
\end{equation}
For $0<\eps<1$ let $\gamma_k(\eps)$ be the number with
$\P(\Gamma_k>\gamma_k(\eps))=\eps$, and put $t_k=\gamma_k(1/e)$.  Shmalo's chains with
$k+1$ states have $\tau_1/\tau_0$ as close as we like to $t_k/k$, and among
$k\le60$ the largest of these numbers is $t_4/4=1.0879\ldots$.  A
counterexample with three states was also given by He \cite{He}.  Both papers
leave the best constant open.  It was found by V\'azquez Velasco \cite{VV}, whose note is dated
22~December 2026.  The next two theorems are in this note, which has the constants for $n\le4$ in
the form $\max_{k\le n-1}t_k/k$.

\begin{theorem}[V\'azquez Velasco \cite{VV}]\label{thm:main}
For every chain and every $t\ge0$,
\begin{equation}\label{eq:main}
 s(t)\;\le\;\P\Bigl(\sum_{j=2}^n\frac{E_j}{\lambda_j}>t\Bigr)
 \;\le\;\max_{1\le k\le n-1}S_k\Bigl(\frac t{\tau_0}\Bigr).
\end{equation}
For every $n\ge2$ and $x>0$ we have
\[
 \sup d(x\tau_0)=\sup\dbar(x\tau_0)=\sup s(x\tau_0)=\max_{1\le k\le n-1}S_k(x),
\]
where the suprema are over all chains with $n$ states.
\end{theorem}

In general the suprema are not attained.  For example, the measures $\nu_x$ that we used for
\eqref{eq:dds} satisfy
$P_t(x,\cdot)-\pi=s(t)(\nu_x-\pi)$, so $d(t)\le(1-\min_y\pi_y)\,s(t)<s(t)$ for every chain.
Here $s(t)>0$ because the matrix $P_t$ is invertible.

\begin{theorem}[V\'azquez Velasco \cite{VV}]\label{thm:const}
The smallest constant $C$ such that $\tau_1\le C\,\tau_0$ for every chain is
\[
 C=\frac{t_4}4=1.08799\,81719\,50\ldots\,.
\]
It is also the smallest constant for which $\min\{t:s(t)\le1/e\}\le C\,\tau_0$
for every chain.  For chains with $n$ states the smallest constant is $1$ for
$n=2$, $t_2/2=1.0730\ldots$ for $n=3$, $t_3/3=1.0860\ldots$ for $n=4$, and
$t_4/4$ for every $n\ge5$, in both cases.
\end{theorem}

\begin{corollary}\label{cor:levels}
Let $0<\eps<1$ and $C(\eps)=\sup_{k\ge1}\gamma_k(\eps)/k$.  For every chain,
$d(t)$, $\dbar(t)$ and $s(t)$ are at most $\eps$ for all $t\ge C(\eps)\tau_0$, and
for none of the three can $C(\eps)$ be replaced by a smaller constant.
Moreover, $C(\eps)=1$ if $\frac12\le\eps<1$, and $C(\eps)=\ln(1/\eps)$ if
$0<\eps\le e^{-x_1}=0.2846\ldots$, where $x_1=1.2564\ldots$ is the positive root
of $e^x=1+2x$.
\end{corollary}

The first part of the corollary follows from \cite[(3)]{VV}, where the constant is given for every
level and every number of states.  The second part is not in that note.  There is no bound of this kind for the uniform distance, as \eqref{eq:two} below shows for
$p\to0$.

We found these results independently on 23~December 2026, and learned of \cite{VV} only when this
paper was finished.  We keep our proof because it can be read on its own:
Section~\ref{sec:upper} contains short proofs of the two known theorems on which \eqref{eq:main}
rests, and the lemma behind the second one also gives the second part of
Corollary~\ref{cor:levels}.

\subsection{Hitting times and commute times}

For $0<p\le\frac12$ and $\lambda>0$ consider the chain with two states that jumps from the
first to the second state at rate $\lambda(1-p)$ and back at rate $\lambda p$.  Its
stationary distribution is $(p,1-p)$, the eigenvalue $\lambda_2$ is $\lambda$, and a short
computation gives
\begin{equation}\label{eq:two}
\begin{gathered}
 \tau_0=\frac1\lambda,\qquad M=\frac{1-p}{\lambda p},\qquad h=\frac1{\lambda p},\qquad
 T=\frac1{\lambda p(1-p)},\\
 d(t)=(1-p)e^{-\lambda t},\qquad\dbar(t)=s(t)=e^{-\lambda t},\qquad
 u(t)=\frac{1-p}p\,e^{-\lambda t}.
\end{gathered}
\end{equation}
The next three theorems say that these chains are extremal for $M$, $h$ and $T$.  For the
uniform distance this is true at all times.

\begin{theorem}\label{thm:unif}
For every chain and every $t>0$,
\begin{align}
 u(t)&\le\max_{0<p\le1/2}\frac{1-p}p\exp\Bigl(-\frac{(1-p)\,t}{pM}\Bigr),\label{eq:uM}\\
 u(t)&\le\max_{0<p\le1/2}\frac{1-p}p\exp\Bigl(-\frac t{ph}\Bigr),\label{eq:uh}\\
 u(t)&\le\max_{0<p\le1/2}\frac{1-p}p\exp\Bigl(-\frac t{p(1-p)T}\Bigr).\label{eq:uT}
\end{align}
\end{theorem}

The right side of \eqref{eq:uM} is $M/(et)$ for $t\le M$ and $e^{-t/M}$ for $t\ge M$, and
the right side of \eqref{eq:uh} is $\frac ht\,e^{-1-t/h}$ for $t\le h$ and $e^{-2t/h}$ for
$t\ge h$.

\begin{theorem}\label{thm:sep}
For every chain we have $s(t)\le e^{-4t/T}$ for $t\ge T/4$ and $\dbar(t)\le e^{-4t/T}$ for
$t\ge T/8$.
\end{theorem}

\begin{theorem}\label{thm:tv}
For every chain,
\begin{align}
 d(t)&\le\tfrac12\,e^{-t/M}&&\text{for }t\ge\tfrac12M,\label{eq:dM}\\
 d(t)&\le\max_{0<p\le1/2}(1-p)\exp\Bigl(-\frac t{ph}\Bigr)&&\text{for }t\ge(\sqrt5-2)h,
 \label{eq:dh}\\
 d(t)&\le\max_{0<p\le1/2}(1-p)\exp\Bigl(-\frac t{p(1-p)T}\Bigr)
 &&\text{for }t\ge\tfrac{2-\sqrt2}4\,T.\label{eq:dT}
\end{align}
\end{theorem}

By \eqref{eq:two}, every bound in these theorems is an equality for a chain with two
states, for each $t$ in the given range and each value of the parameter.  In
Theorem~\ref{thm:sep} and \eqref{eq:dM} it is the chain with $p=\frac12$.  The ranges of $t$
cannot be enlarged.

\begin{theorem}\label{thm:range}
For $0<x<\frac14$ there is a chain with three states and $s(xT)>e^{-4x}$, and for
$0<x<\frac18$ there is one with $\dbar(xT)>e^{-4x}$.  There are also chains with three states
such that
\begin{align*}
 d(xM)&>\max_{0<p\le1/2}(1-p)\exp\Bigl(-\frac{(1-p)\,x}p\Bigr)&&\text{if }0<x<\tfrac12,\\
 d(xh)&>\max_{0<p\le1/2}(1-p)\exp\Bigl(-\frac xp\Bigr)&&\text{if }0<x<\sqrt5-2,\\
 d(xT)&>\max_{0<p\le1/2}(1-p)\exp\Bigl(-\frac x{p(1-p)}\Bigr)
 &&\text{if }0<x<\tfrac{2-\sqrt2}4 .
\end{align*}
\end{theorem}

So for $d$, $\dbar$ and $s$ the chains with two states are extremal exactly in the ranges of
Theorems~\ref{thm:sep} and~\ref{thm:tv}.  For smaller $t$ we do not know the extremal chains,
but Proposition~\ref{prop:below} gives close bounds for the separation shortly before $T/4$.
Solving for $t$ we get the best constants for the mixing times.

\begin{corollary}\label{cor:hit}
Let $\phi=(\sqrt5-1)/2$.  For every chain the time $\min\{t:d(t)\le\eps\}$ is at most
\begin{align*}
 &M\ln\frac1{2\eps}&&\text{if }0<\eps\le\tfrac12e^{-1/2}=0.3032\ldots,\\
 &h\max_{0<p\le1/2}p\ln\frac{1-p}\eps&&\text{if }0<\eps\le\phi e^{-\phi}=0.3331\ldots,\\
 &T\max_{0<p\le1/2}p(1-p)\ln\frac{1-p}\eps
 &&\text{if }0<\eps\le2^{-1/2}e^{-2^{-1/2}}=0.3486\ldots,
\end{align*}
and none of the three factors of $M$, $h$ and $T$ can be replaced by a smaller one.  For
$\eps=\frac14$ they are $\ln2$, $0.35489\ldots$ and $0.21796\ldots$.
\end{corollary}

For larger $\eps<1$ the best factors are larger than those that chains with two states give, by
Theorem~\ref{thm:range}.

In the same way Theorem~\ref{thm:unif} gives the last row of the table: for
$\eps=\frac14$ the factors are $\ln4$, the number $0.71782\ldots$ whose product with its
exponential is $4/e$, and
$\max_pp(1-p)\ln(4(1-p)/p)=0.46992\ldots$.  Theorem~\ref{thm:sep} gives the third and
the fourth row, because $T\le2h$ and $T\le4M$, and Lemma~\ref{lem:gap} below, which is
known, gives the first.

All theorems, corollaries and propositions of this paper have also been proved in Lean, for
continuous time.  The end of the paper says what this covers.

\subsection{Remarks}

\begin{remark}\label{rem:known}
\emph{Earlier results for $\tau_0$.}  The two inequalities in \eqref{eq:main} come from two
different parts of the literature, and V\'azquez Velasco \cite{VV} put them together first.  The
first is the continuous-time form of a theorem of Jerison \cite[Theorem~1.4]{Jer}, who found for every reversible chain
in discrete time with nonnegative eigenvalues $\beta_j$ a strong stationary time that is a
sum of independent geometric variables with means $1/(1-\beta_j)$.  It continues work of
Matthews \cite{Mat}, Fill \cite{Fil09a,Fil09b} and Miclo \cite{Mic}, and it rests on a
theorem of Micchelli and Willoughby \cite{MW}.  For birth-and-death chains it is an
equality \cite{DSC,Fil09a}.  The second inequality is a theorem of Abbe, Huang and Telatar
\cite{AHT}, who proved a conjecture of Telatar about channels with several antennas.  It
also follows from a theorem of Rinott, Scarsini and Yu \cite{RSY} about a game between teams
of gladiators.  For squares of Gaussian variables such an inequality is due to Sz\'ekely and
Bakirov \cite{SB}.  Since $2E_1$ has the law of a sum of two such squares, their theorem can be
used in place of Lemma~\ref{lem:RSY} to find the constant in Theorem~\ref{thm:const}: at the
level $1/e$ the extremal number of equal squares is $8$, which means four exponential
variables.
\end{remark}

\begin{remark}
\emph{Earlier results for hitting times.}  Levin and Peres
\cite[Theorem~10.22 and Remark~10.23]{LP} prove for lazy reversible chains in discrete time
that $\min\{t:u(t)\le\frac14\}\le4M+1$ and
$\min\{t:d(t)\le\frac14\}\le2M+1\le2h+1$.  Hermon \cite[Theorem~1]{Her} bounds
$u(t)$ for $t\ge1/\lambda_2$ in terms of $M$ and $\lambda_2$, by an optimization over the other
eigenvalues.  With $\lambda_2\ge1/M$ his bound gives \eqref{eq:uM} for $t\ge M$ and then
\eqref{eq:dM}, so the upper bounds in the column of $M$ in Table~\ref{tab} follow from his theorem, and
we use his idea in Sections~\ref{sec:hit} and~\ref{sec:tv}.  The bound $\lambda_2\ge4/T$ is due to
Lenz, Schmidt and Stollmann \cite[Theorem~3.6]{LSS}, who state it for the resistance metric.
For $h$ and $T$ we have not found the other constants of the table in the literature, and for
Theorem~\ref{thm:range} we know of no earlier result.
\end{remark}

\begin{remark}\label{rem:disc}
\emph{Discrete time.}  Let $P$ be the transition matrix of an irreducible reversible
chain in discrete time with nonnegative eigenvalues, for example a lazy chain, that is, one
with $P(x,x)\ge\frac12$ for all $x$.  Then Theorems~\ref{thm:unif}, \ref{thm:sep}
and~\ref{thm:tv} hold for the powers $P^t$, $t=1,2,\dots$, in place of $P_t$, where $M$, $h$
and $T$ are defined by the hitting times of this chain.  We prove this in
Section~\ref{sec:disc}.  So, for example, a lazy reversible chain satisfies
$\min\{t:d(t)\le\frac14\}\le\lceil0.3549\,h\rceil$, where $0.3549$ is the constant
$0.35489\ldots$ of Corollary~\ref{cor:hit}, rounded up.  The matrices $P=I+\delta Q$ with small
$\delta$ show that the exact constants remain best possible.
\end{remark}

\begin{remark}
The variance of $\sum_jE_j/\lambda_j$ is $\sum_j\lambda_j^{-2}\le\tau_0/\lambda_2$.  By
\eqref{eq:main} and Cantelli's inequality, $s(t)\le\eps$ for
$t\ge\tau_0+\sqrt{(\frac1\eps-1)\,\tau_0/\lambda_2}$.  So if $\lambda_2\tau_0\to\infty$ for a
sequence of chains, then $\min\{t:s(t)\le\eps\}\le(1+o(1))\,\tau_0$ for every $\eps$.  As a
bound for all such sequences this is best possible, since for the chains of
Section~\ref{sec:sharp} with $n=k+1\to\infty$ and small $\delta$ we have
$\lambda_2\tau_0\to\infty$ and $d(x\tau_0)\to1$ for $x<1$.  For a single sequence the time can be
much shorter.  If all rates $Q(x,y)$ with $x\ne y$ are equal to $\frac1n$, then
$\lambda_2\tau_0=\tau_0=n-1$, but $s(t)=e^{-t}$.
\end{remark}

\begin{remark}
Reversibility is needed.  On the directed cycle with $n$ states and rate $1$ all four
parameters are at most $n$, but the mixing times are of order $n^2$.
\end{remark}

\section{Kemeny's constant: the upper bound}\label{sec:upper}

The first inequality in \eqref{eq:main} uses the following theorem.  We give a short proof,
so that this paper can be read on its own.

\begin{lemma}[Micchelli and Willoughby {\cite[Theorem~3.2]{MW}}]\label{lem:MW}
Let $A$ be a symmetric matrix with nonnegative entries and with eigenvalues
$\theta_1\le\dots\le\theta_n$.  Then for $1\le k\le n$ all entries of
$(A-\theta_1I)(A-\theta_2I)\cdots(A-\theta_kI)$ are nonnegative.
\end{lemma}

\begin{proof}
We use induction on $n$.  For $k=n$ the product is $0$, also if $n=1$.  Let $1\le k<n$, and let
$p_k(t)=\prod_{i\le k}(t-\theta_i)$.  We show that the last column of $p_k(A)$ is nonnegative;
the same is then true for every column, because the rows and columns can be renumbered.  Let $B$
be the matrix $A$ without its last row and column, let $b\ge0$ be the last column of $A$ without
its last entry, and let $\nu_1\le\dots\le\nu_{n-1}$ be the eigenvalues of $B$.  Then
$\nu_i\le\theta_{i+1}$ for all $i$.  By Cramer's rule the last column of $(tI-A)^{-1}$ has the last
entry $\prod_{i<n}(t-\nu_i)/\prod_{i\le n}(t-\theta_i)$, and its other entries are this
number times $(tI-B)^{-1}b$.  With $q_j(t)=\prod_{i\le j}(t-\nu_i)$ and
$r_j(t)=\prod_{j<i<n}(t-\nu_i)$ we have
\[
 \prod_{i<n}(t-\nu_i)\,(tI-B)^{-1}=\sum_{j=0}^{n-2}r_{j+1}(t)\,q_j(B),
\]
because multiplication by $tI-B=(t-\nu_{j+1})I-(B-\nu_{j+1}I)$ turns the right side into a
telescoping sum with the value $r_0(t)I-q_{n-1}(B)=r_0(t)I$.  Now
$p_k(A)=\frac1{2\pi i}\oint p_k(t)(tI-A)^{-1}\,dt$ over a large circle, and
$\frac1{2\pi i}\oint r(t)\prod_{i>k}(t-\theta_i)^{-1}\,dt$ is the divided difference
$r[\theta_{k+1},\dots,\theta_n]$ of the polynomial $r$.  Hence the last column of $p_k(A)$ has the
last entry $r_0[\theta_{k+1},\dots,\theta_n]$, and the vector of its other entries is
\[
 \sum_{j=0}^{n-2}r_{j+1}[\theta_{k+1},\dots,\theta_n]\;q_j(B)\,b .
\]
By the induction hypothesis $q_j(B)$ has nonnegative entries.  It remains to see that
$r_j[\theta_{k+1},\dots,\theta_n]\ge0$ for $0\le j<n$.  For a polynomial $g$ and numbers
$z_1,\dots,z_l$ the function $(t-\nu)g(t)$ has the divided difference
\[
 (z_l-\nu)\,g[z_1,\dots,z_l]+g[z_1,\dots,z_{l-1}],
\]
without the second term if $l=1$.  We use this to remove the factors of $r_j$ one after the
other, beginning with $t-\nu_{n-1}$.  When the factor $t-\nu_i$ is removed, the last point is
$\theta_e$ with $e\ge i+1$, and $\theta_e-\nu_i\ge0$.  In the end only divided differences of the
constant $1$ remain, and these are $0$ or $1$.
\end{proof}

\begin{proposition}\label{prop:sep}
For every $t\ge0$ we have
$s(t)\le\P\bigl(\sum_{j=2}^nE_j/\lambda_j>t\bigr)$.
\end{proposition}

\begin{proof}
Let $\mu_1\ge\dots\ge\mu_{n-1}>0$ be the numbers $\lambda_2,\dots,\lambda_n$ in
decreasing order.  Put $A_0=I$ and
\[
 A_k=\prod_{j=1}^k\frac{Q+\mu_jI}{\mu_j},\qquad 1\le k\le n-1.
\]
\emph{Each $A_k$ is a stochastic matrix.}  Its row sums are $1$ because
$Q\one=0$.  Let $D$ be the diagonal matrix with entries $\pi_x$.  By
reversibility $D^{1/2}QD^{-1/2}$ is symmetric, so for large $c$ the matrix
$A=cI+D^{1/2}QD^{-1/2}$ is symmetric with nonnegative entries, and its
eigenvalues are $c-\mu_1\le\dots\le c-\mu_{n-1}<c$.  By Lemma~\ref{lem:MW} the
matrix
\[
 \prod_{j=1}^k\bigl(A-(c-\mu_j)I\bigr)
 =D^{1/2}\Bigl(\prod_{j=1}^k(Q+\mu_jI)\Bigr)D^{-1/2}
\]
has nonnegative entries, and so has $A_k$.

\emph{Every row of $A_{n-1}$ is $\pi$.}  By reversibility the eigenvectors of $Q$ span
all functions on $V$, and those with nonzero eigenvalues are orthogonal to $\one$ in
$L^2(\pi)$.  So $A_{n-1}$ and the map $f\mapsto\sum_y\pi_yf(y)\one$ both send these
eigenvectors to $0$ and $\one$ to $\one$, and hence they are equal.

\emph{A formula for $P_t$.}  Let $N$ be the process on $\{0,\dots,n-1\}$ that
starts at $0$, jumps from $k$ to $k+1$ at rate $\mu_{k+1}$ for $k\le n-2$, and
stays at $n-1$, and let $p_k(t)=\P(N_t=k)$.  From the definition,
\[
 A_kQ=\mu_{k+1}(A_{k+1}-A_k)\quad(k\le n-2),\qquad A_{n-1}Q=0.
\]
So $B_t=\sum_kp_k(t)A_k$ satisfies $B_0=I$ and
\[
 B_t'=\sum_{k=0}^{n-2}p_k(t)\,\mu_{k+1}(A_{k+1}-A_k)=B_tQ,
\]
and therefore $P_t=\sum_{k=0}^{n-1}p_k(t)A_k$.  All terms are nonnegative, so for
all $x,y$ we have $P_t(x,y)\ge p_{n-1}(t)\,\pi_y$, that is,
$s(t)\le1-p_{n-1}(t)$.  Finally, $N$ reaches $n-1$ after a sum of independent
exponential times with rates $\mu_1,\dots,\mu_{n-1}$.
\end{proof}

\begin{lemma}[Abbe, Huang and Telatar]\label{lem:RSY}
Let $a_1,\dots,a_m\ge0$ with $a_1+\dots+a_m=1$, and let $x>0$.  Then
\[
 \P\Bigl(\sum_{i=1}^ma_iE_i>x\Bigr)\le\max_{1\le k\le m}S_k(x).
\]
\end{lemma}

This is proved in \cite{AHT}.  It is also the limit $N\to\infty$ of \cite[Theorem~4.3(a)]{RSY}, where
$x$ is replaced by $x$ times the mean of $N$ independent exponential variables.  The following
proof has the same plan as these two, but its last step is shorter, and we use this step again in
Section~\ref{sec:const}.

\begin{lemma}\label{lem:mode}
Let $b_1,\dots,b_r>0$ with $r\ge2$, and let $v$ be the density of $b_1E_1+\dots+b_rE_r$ on
$(0,\infty)$.  There is a number $m>0$ such that $v'>0$ on $(0,m)$ and $v'<0$ on $(m,\infty)$.
\end{lemma}

\begin{proof}
Let $w$ be the density of $b_1E_1+\dots+b_{r-1}E_{r-1}$.  The Laplace transform of $v$ is that
of $w$ divided by $1+b_rs$, and $v(0)=0$, so
\begin{equation}\label{eq:vw}
 v+b_rv'=w .
\end{equation}
By induction there is an $m'\ge0$ such that $w'>0$ on $(0,m')$ and $w'<0$ on $(m',\infty)$; for
$r=2$ we have $m'=0$.  For $0<y\le m'$
\[
 v(y)=\int_0^{y/b_r}w(y-b_rz)\,e^{-z}\,dz<w(y),
\]
so $v'>0$ on $(0,m']$, and if $m'=0$, then $v'(0+)=w(0+)/b_r>0$.  At a zero $y>m'$ of $v'$ we
have $b_rv''(y)=w'(y)<0$ by \eqref{eq:vw}.  So $v'$ has at most one zero, and it has one because
$v(y)\to0$ as $y\to\infty$.
\end{proof}

We call $m$ the mode of $v$.  The proof shows that the mode becomes larger if a term is added to the
sum.

\begin{lemma}\label{lem:T}
Let $k\ge1$ and $x>0$, let $E_0$ be exponential with mean $1$ and independent of $\Gamma_k$, and for
$0\le a\le\frac1{k+1}$ let
\[
 T(a)=\P\Bigl(aE_0+\frac{1-a}k\,\Gamma_k>x\Bigr),\qquad\text{so that}\quad
 T(0)=S_k(x),\quad T\bigl(\tfrac1{k+1}\bigr)=S_{k+1}(x).
\]
Then $T(a)\le\max\{S_k(x),S_{k+1}(x)\}$ for all $a$.  Moreover $S_{k+1}(x)>S_k(x)$ if $x\le1$, and
$S_{k+1}(x)<S_k(x)$ if $x>\frac{k+2}{k+1}$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:RSY} and Lemma~\ref{lem:T}]
\emph{Changing two weights.}  Let $S=\sum_ia_iE_i$.  For $i\ne j$ with $a_i,a_j>0$ let $u_{ij}$ be
the density of $S+a_iE'+a_jE''$, where $E'$ and $E''$ are two more independent exponential
variables with mean $1$.  If we replace $a_i$ by $a_i+\delta$ and $a_j$ by $a_j-\delta$, then
\begin{equation}\label{eq:pair}
 \frac{\partial}{\partial\delta}\,\P(S>x)\Big|_{\delta=0}=(a_j-a_i)\,u_{ij}'(x) .
\end{equation}
Indeed, let $L(s)=\prod_i(1+a_is)^{-1}$ be the Laplace transform of the density of $S$.  Then
\[
 \frac{\partial L}{\partial\delta}\Big|_{\delta=0}
 =\Bigl(\frac s{1+a_js}-\frac s{1+a_is}\Bigr)L(s)
 =\frac{(a_i-a_j)\,s^2L(s)}{(1+a_is)(1+a_js)}
\]
is the Laplace transform of $(a_i-a_j)u_{ij}''$, and we integrate over $(x,\infty)$.

\emph{At most two values.}  Let $(a_1,\dots,a_m)$ be a point where $\P(S>x)$ is largest.  We
show that $0<a_1\le a_2<a_3$ is impossible, also after a renumbering.  Suppose that this holds.  By
\eqref{eq:pair} for the indices $1$ and $3$ we have $u_{13}'(x)=0$.  If $a_1<a_2$, then
$u_{12}'(x)=0$ in the same way.  If $a_1=a_2$, then $u_{12}'(x)\ge0$, because otherwise by
\eqref{eq:pair} the weights $a_1+\delta$ and $a_1-\delta$ with a small $\delta>0$ would give a
larger probability.  Let $w$ be the density of $S+a_1E'$, and let $v$ be the density of
$S+a_1E'+a_2E''+a_3E'''$.  As in \eqref{eq:vw},
\[
 u_{12}+a_2u_{12}'=w=u_{13}+a_3u_{13}',\qquad v+a_3v'=u_{12},\qquad v+a_2v'=u_{13} .
\]
The first relation gives $u_{12}(x)\le u_{13}(x)$, and by the other two
$(a_3-a_2)v'(x)=u_{12}(x)-u_{13}(x)\le0$.  But $u_{12}'(x)\ge0$ says that $x$ is not larger than the mode
of $u_{12}$, which is smaller than the mode of $v$.  So $v'(x)>0$, a contradiction.

Therefore either all nonzero numbers $a_i$ are equal, and $\P(S>x)=S_k(x)$, where $k$ is their number,
or one of them, $a$, is smaller than the others, and these are equal to $b=\frac{1-a}k$, where
$k\le m-1$ is their number.  In the second case $\P(S>x)=T(a)$ with $0<a<\frac1{k+1}$.  So
Lemma~\ref{lem:RSY} follows from Lemma~\ref{lem:T}.

\emph{One weight against the others.}  Let $0<a<\frac1{k+1}$ and $b=\frac{1-a}k$, so that $a<b$.  By
\eqref{eq:pair} we have $T'(a)=(b-a)u'(x)$, where $u$ is the density of the sum of $a\Gamma_2$ and an
independent copy of $b\Gamma_{k+1}$.  We differentiate the convolution
\[
 u(y)=\int_0^y\frac{z\,e^{-z/a}}{a^2}\cdot\frac{(y-z)^k\,e^{-(y-z)/b}}{k!\,b^{k+1}}\,dz
\]
and see that, with a positive factor $C$ and with $c=\frac1a-\frac1b>0$,
\[
 u'(x)=C\int_0^xz(x-z)^{k-1}\,(kb-x+z)\,e^{-cz}\,dz .
\]
Let $\mu$ and $\sigma^2$ be the mean and the variance of the probability density on $(0,x)$ that is
proportional to $z(x-z)^{k-1}e^{-cz}$.  Since $kb=1-a$, the sign of $T'(a)$ is the sign of
\[
 W(a)=\mu-(x-1+a) .
\]
The integral of the derivative of $z^2(x-z)^ke^{-cz}$ over $(0,x)$ is $0$, and this says that
$2x-(k+2)\mu-cx\mu+c(\mu^2+\sigma^2)=0$, that is,
\[
 \sigma^2=\mu(x-\mu)+\frac{(k+2)\mu-2x}c .
\]
At a zero of $W$ we have $\mu=x-1+a$, and with $\frac1c=\frac{a(1-a)}{1-(k+1)a}$ this becomes
\[
 \sigma^2=\frac{(1-a)^2(x-1-a)}{1-(k+1)a} .
\]
Moreover $\frac{d\mu}{dc}=-\sigma^2$ and $\frac{dc}{da}=-\frac1{a^2}-\frac k{(1-a)^2}$.  So at a zero
of $W$
\[
 W'(a)=\sigma^2\Bigl(\frac1{a^2}+\frac k{(1-a)^2}\Bigr)-1
 =\frac{(x-1-a)\bigl((1-a)^2+ka^2\bigr)}{a^2(1-(k+1)a)}-1,
\]
and this has the sign of
\[
 x-1-\psi(a),\qquad\psi(a)=\frac{a(1-a)}{(1-a)^2+ka^2}=\frac\rho{1+k\rho^2},\quad\rho=\frac a{1-a} .
\]
Since $0<\rho<\frac1k$, the function $\psi$ is strictly increasing, and it increases from $0$ to
$\frac1{k+1}$.  Finally, for $a\to\frac1{k+1}$ we have $c\to0$, $\mu\to\frac{2x}{k+2}$ and
\[
 W(a)\to\frac k{k+2}\Bigl(\frac{k+2}{k+1}-x\Bigr) .
\]

If $x>\frac{k+2}{k+1}$, then $W<0$ near the right end of the interval, and $W'>0$ at every zero,
because $x-1>\frac1{k+1}>\psi$.  So $W$ has no zero, $T$ is strictly decreasing, and
$S_{k+1}(x)<S_k(x)$.

If $x<\frac{k+2}{k+1}$, then $W>0$ near the right end.  Suppose that $W$ changes its sign from plus to
minus at some point.  There $W'\le0$ and hence $\psi\ge x-1$.  Later $W$ changes its sign from
minus to plus, and there $W'\ge0$ and $\psi\le x-1$.  This is impossible, because $\psi$ is strictly
increasing.  So $T$ first decreases, on an interval that may be empty, and then increases, and
$T\le\max\{T(0),T(\frac1{k+1})\}$.  For $x=\frac{k+2}{k+1}$ this follows by continuity in $x$.  If
$x\le1$, then $x-1<\psi$ on the whole interval, so $W'<0$ at every zero of $W$, and hence $W$ has no
zero, $T$ is strictly increasing, and $S_{k+1}(x)>S_k(x)$.
\end{proof}

The second inequality in \eqref{eq:main} follows with $m=n-1$, with the weights
$1/(\lambda_j\tau_0)$, which add up to $1$ by \eqref{eq:tau0}, and with
$x=t/\tau_0$.

\section{Kemeny's constant: sharpness}\label{sec:sharp}

Let $1\le k\le n-1$ and $x>0$.  We show that there are chains with $n$ states for
which $d(x\tau_0)$ is as close as we like to $S_k(x)$ or larger.  With
\eqref{eq:dds} and \eqref{eq:main} this proves the second part of
Theorem~\ref{thm:main}.  For $n=k+1$ the chains are Shmalo's \cite{Shm}.  V\'azquez Velasco
\cite{VV} uses other chains, on a path with $n$ states on which the rates may differ.

Let $R>1$ and $0<\delta<1$.  The states are $0,1,\dots,n-1$.  For $1\le i\le k$
the chain jumps from $i$ to $i-1$ at rate $1$ and from $i-1$ to $i$ at rate
$\delta$.  For $k<i\le n-1$ it jumps from $i$ to $0$ at rate $R$ and from $0$ to $i$ at
rate $\delta$.  The graph of possible jumps is a tree, so the chain is reversible.
Let $\delta\to0$ with $R$ fixed.  The generator converges to a triangular matrix
with diagonal entries $0$ (once), $-1$ ($k$ times) and $-R$ ($n-1-k$ times), so
\[
 \tau_0\to\tau^*=k+\frac{n-1-k}R .
\]
Also $\pi_0\to1$, and, uniformly for $t$ in bounded intervals,
$P_t(k,0)\to\P(\Gamma_k\le t)$, because in the limit the chain goes from $k$ down
to $0$ in $k$ steps of rate $1$ and stays there.  Since
$d(t)\ge\pi_0-P_t(k,0)$, we get
\[
 \liminf_{\delta\to0}d(x\tau_0)\ge\P(\Gamma_k>x\tau^*).
\]
As $R\to\infty$ the right side tends to $\P(\Gamma_k>xk)=S_k(x)$.\qed

\section{Kemeny's constant: the constants}\label{sec:const}

To find the largest of the numbers $S_k(x)$ we compare neighbours.

\begin{lemma}\label{lem:cross}
For every $k\ge1$ there is a number $x_k$ with $1<x_k\le\frac{k+2}{k+1}$ such that
$S_{k+1}(x)>S_k(x)$ for $0<x<x_k$ and $S_{k+1}(x)<S_k(x)$ for $x>x_k$.
\end{lemma}

\begin{proof}
Put $z=(k+1)x$.  Integration by parts gives
$\P(\Gamma_{k+1}>z)=\P(\Gamma_k>z)+z^ke^{-z}/k!$, so
\[
 S_{k+1}(x)-S_k(x)=\frac{z^ke^{-z}}{k!}-\int_{kx}^{z}\frac{u^{k-1}e^{-u}}{(k-1)!}\,du
 =\frac{z^ke^{-z}}{k!}\bigl(1-J_k(x)\bigr),
\]
where the substitution $u=z(1-v)$ gives
\[
 J_k(x)=k\int_0^{1/(k+1)}(1-v)^{k-1}e^{(k+1)xv}\,dv .
\]
$J_k$ is continuous and strictly increasing, and by Lemma~\ref{lem:T} we have $J_k(1)<1$ and
$J_k(x)>1$ for $x>\frac{k+2}{k+1}$.
\end{proof}

For $k=1$ the condition $S_2(x)=S_1(x)$ reads $1+2x=e^x$, so $x_1$ is the number in
Corollary~\ref{cor:levels}.  The table lists $t_k/k$, the values of $S_k$ at the
point $c=t_4/4$, and $x_k$, all rounded.  Interval arithmetic confirms that
$1.0879981719<c<1.0879981720$ and that $S_k(c)<1/e=0.367879\ldots$ for all $k\le11$
other than $4$.

\begin{center}\small
\begin{tabular}{r@{\qquad}lll@{\qquad\qquad}r@{\qquad}lll}
$k$&$t_k/k$&$S_k(c)$&$x_k$&$k$&$t_k/k$&$S_k(c)$&$x_k$\\[2pt]
1&1       &0.33689&1.25643&7 &1.08225&0.36248&1.04544\\
2&1.07310 &0.36046&1.14379&8 &1.07983&0.35968&1.03998\\
3&1.08608 &0.36671&1.10022&9 &1.07751&0.35672&1.03570\\
4&1.08800 &0.36788&1.07698&10&1.07532&0.35368&1.03224\\
5&1.08682 &0.36694&1.06251&11&1.07328&0.35060&1.02940\\
6&1.08467 &0.36499&1.05262
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:const}]
Let $c=t_4/4$, so that $S_4(c)=1/e$.  For $k\ge11$ we have
$c>\frac{13}{12}\ge\frac{k+2}{k+1}\ge x_k$, so $S_{k+1}(c)<S_k(c)$ by
Lemma~\ref{lem:cross}.  With the values for $k\le11$ this shows that
$S_k(c)\le1/e$ for all $k$.  By \eqref{eq:dds} and \eqref{eq:main},
$\dbar(c\tau_0)\le s(c\tau_0)\le1/e$ for every chain.  If $C<c$, then $S_4(C)>1/e$,
and by Theorem~\ref{thm:main} there is a chain with five states with
$\dbar(C\tau_0)>1/e$ and $s(C\tau_0)>1/e$, so $C$ is not large enough for either
inequality.

In the same way one sees that for chains with $n$ states the smallest constant is the least
$x$ with $\max_{k\le n-1}S_k(x)\le1/e$, which is $\max_{k\le n-1}t_k/k$.  This is $t_4/4$ for
$n\ge5$, because $S_k(c)\le1/e$ means that $t_k/k\le c$.  For $n\le4$ see the table.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:levels}]
The functions $S_k$ are continuous and strictly decreasing, so $S_k(x)\le\eps$ if and
only if $x\ge \gamma_k(\eps)/k$.  Hence for $t\ge C(\eps)\tau_0$ the right side of
\eqref{eq:main} is at most $\eps$.  If $C<C(\eps)$, then $S_k(C)>\eps$ for some $k$,
and by Theorem~\ref{thm:main} there is a chain with $d(C\tau_0)>\eps$.

Let $\eps\ge\frac12$.  By Lemma~\ref{lem:T} the numbers $S_k(1)=\P(\Gamma_k>k)$ increase in $k$
(see also \cite[Corollary~6.2(d)]{RSY}), and by the central limit theorem they tend to
$\frac12$.  So $S_k(1)<\frac12\le\eps$, that is, $\gamma_k(\eps)\le k$ for every $k$.  By the
law of large numbers $\gamma_k(\eps)/k\to1$, and so $C(\eps)=1$.

Let $\eps\le e^{-x_1}$ and $x=\ln(1/\eps)\ge x_1$.  Then $S_1(x)=\eps$, and
$S_2(x)\le S_1(x)$ by the definition of $x_1$.  The table gives $x_2<x_1$, and for $k\ge3$ we have
$x_k\le\frac{k+2}{k+1}\le\frac54<x_1$.  So
$S_{k+1}(x)<S_k(x)$ for all $k\ge2$, and therefore $S_k(x)\le\eps$ for all $k$.  Hence
$C(\eps)\le x$, and $C(\eps)\ge \gamma_1(\eps)=x$.
\end{proof}

\section{The uniform distance and the separation}\label{sec:hit}

In this section and the next one we compare the chain with its hitting times.  Let
$f_1=\one,f_2,\dots,f_n$ be functions on $V$ that are orthonormal in $L^2(\pi)$ and satisfy
$Qf_j=-\lambda_jf_j$.  Sums over $j$ run from $2$ to $n$.  For a given time $t>0$ put
$q_j=e^{-\lambda_jt}$.  Then
\begin{equation}\label{eq:spec}
 \frac{P_t(x,y)}{\pi_y}=1+\sum_jq_jf_j(x)f_j(y).
\end{equation}
With $G(x,y)=\sum_jf_j(x)f_j(y)/\lambda_j$ we have
\begin{equation}\label{eq:hit}
\begin{gathered}
 \E_xH_y=G(y,y)-G(x,y),\qquad\E_\pi H_y=G(y,y)=\sum_j\frac{f_j(y)^2}{\lambda_j},\\
 \E_xH_y+\E_yH_x=\sum_j\frac{(f_j(x)-f_j(y))^2}{\lambda_j}.
\end{gathered}
\end{equation}
These formulas are well known \cite[Chapters~2 and~3]{AF}.  For the first, \eqref{eq:spec}
at time $0$ shows that $Q$ maps the function $x\mapsto G(x,y)$ to
$1-\one_{\{x=y\}}/\pi_y$.  So $x\mapsto G(y,y)-G(x,y)$ vanishes at $y$ and $Q$ maps it to
$-1$ at all other states, and $x\mapsto\E_xH_y$ is the only function with these two
properties.  The other two formulas follow, because $\sum_x\pi_xG(x,y)=0$.

\begin{lemma}\label{lem:gap}
For $2\le j\le n$ we have $\lambda_j\ge4/T$.  Moreover $T\le2h$ and $T\le4M$, so
$\lambda_j\ge2/h$ and $\lambda_j\ge1/M$.
\end{lemma}

All of this is known; see \cite[Theorem~3.6]{LSS} for the first bound and \cite[(4.2)]{AF} for
$T\le4M$.

\begin{proof}
Let $f_j$ be largest at $x$ and smallest at $y$.  Then
$(f_j(x)-f_j(z))(f_j(z)-f_j(y))\ge0$ for all $z$, and averaging over $z$ with the weights
$\pi_z$ gives $-f_j(x)f_j(y)-1\ge0$.  Hence
\[
 1\le-f_j(x)f_j(y)\le\tfrac14\bigl(f_j(x)-f_j(y)\bigr)^2\le\tfrac14\lambda_jT
\]
by \eqref{eq:hit}.  Clearly $T\le2h$, and $T\le4M$ follows from \eqref{eq:hit} and
$(\alpha-\beta)^2\le2\alpha^2+2\beta^2$.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:unif}}

By \eqref{eq:spec} and the Cauchy--Schwarz inequality,
\[
 \Bigl|\frac{P_t(x,y)}{\pi_y}-1\Bigr|
 \le\Bigl(\sum_jq_jf_j(x)^2\Bigr)^{1/2}\Bigl(\sum_jq_jf_j(y)^2\Bigr)^{1/2},
\]
so $u(t)$ is the largest of the numbers $P_t(x,x)/\pi_x-1=\sum_jq_jf_j(x)^2$.  Let $x$ be a
state where it is attained, and put $k=u(t)$ and $\varphi_j=f_j(x)$, so that
\begin{equation}\label{eq:k}
 k=\sum_j\varphi_j^2q_j .
\end{equation}

\emph{The bound \eqref{eq:uM}.}  Since $\sum_j\varphi_j^2/\lambda_j=\E_\pi H_x\le M$, we get
$k\le M\max_j\lambda_jq_j$ from \eqref{eq:k}.  By Lemma~\ref{lem:gap} we can write
$\lambda_jM=\frac{1-p}p$ with $0<p\le\frac12$.

For the other two bounds let $g(y)=P_t(y,x)/\pi_x=1+\sum_j\varphi_jq_jf_j(y)$.  The choice of $x$
implies that $g\le1+k$, and the mean of $g$ under $\pi$ is $1$.

\emph{The bound \eqref{eq:uh}.}  The function $H(y)=\E_yH_x=G(x,x)-G(y,x)$ is at most $h$, so
\[
 0\le\sum_y\pi_y\,(1+k-g(y))(h-H(y))=kh-k\,G(x,x)-\sum_j\frac{\varphi_j^2q_j}{\lambda_j}.
\]
Here $G(x,x)=\sum_j\varphi_j^2/\lambda_j$, and $k=\sum_j\varphi_j^2q_j$, so this says that
$\sum_j\varphi_j^2\bigl(hq_j-(k+q_j)/\lambda_j\bigr)\ge0$.  Hence
$hq_j\ge(k+q_j)/\lambda_j$ for some $j$, that is, $k\le(h\lambda_j-1)q_j$.  By
Lemma~\ref{lem:gap} we can write $h\lambda_j=\frac1p$ with $0<p\le\frac12$, which gives
\eqref{eq:uh}.

\emph{The bound \eqref{eq:uT}.}  By \eqref{eq:hit},
$\sum_j(\varphi_j-f_j(y))^2/\lambda_j\le T$ for every $y$.  We average this with the weights
$\pi_y(1+k-g(y))$, which are nonnegative and have the sum $k$.  By the Cauchy--Schwarz
inequality
\[
 k\sum_y\pi_y(1+k-g(y))(\varphi_j-f_j(y))^2
 \ge\Bigl(\sum_y\pi_y(1+k-g(y))(\varphi_j-f_j(y))\Bigr)^2=\varphi_j^2(k+q_j)^2 .
\]
So $\sum_j\varphi_j^2(k+q_j)^2/\lambda_j\le k^2T=kT\sum_j\varphi_j^2q_j$, and hence
$(k+q_j)^2\le kT\lambda_jq_j$ for some $j$.  Write $\lambda_jT=\frac1{p(1-p)}$ with
$0<p\le\frac12$, and $k=zq_j$.  Then $p(1-p)(z+1)^2\le z$.  There is equality for
$z=\frac p{1-p}$ and for $z=\frac{1-p}p$, so $z\le\frac{1-p}p$, and \eqref{eq:uT}
follows.\qed

\subsection*{Proof of Theorem~\ref{thm:sep}}

By \eqref{eq:spec}, the inequality $-4\alpha\beta\le(\alpha-\beta)^2$ and \eqref{eq:hit},
\[
 1-\frac{P_t(x,y)}{\pi_y}=-\sum_jq_jf_j(x)f_j(y)
 \le\frac14\sum_jq_j\bigl(f_j(x)-f_j(y)\bigr)^2\le\frac T4\max_j\lambda_jq_j .
\]
For $t\ge T/4$ the function $\lambda e^{-\lambda t}$ is decreasing for $\lambda\ge4/T$, so by
Lemma~\ref{lem:gap} the right side is at most $e^{-4t/T}$.

For $A\subset V$ we expand the indicator function of $A$:
\begin{equation}\label{eq:A}
 \one_A=\pi(A)+\sum_jc_jf_j,\qquad\sum_jc_j^2=\pi(A)(1-\pi(A))\le\tfrac14 .
\end{equation}
Then $P_t(x,A)-P_t(y,A)=\sum_jc_jq_j(f_j(x)-f_j(y))$, and by the Cauchy--Schwarz inequality
and \eqref{eq:hit} the square of this is at most
$T\sum_jc_j^2q_j^2\lambda_j\le\frac T4\max_j\lambda_jq_j^2$.  For $t\ge T/8$ the function
$\lambda e^{-2\lambda t}$ is decreasing for $\lambda\ge4/T$, so this is at most
$e^{-8t/T}$.\qed

\section{The total variation distance from equilibrium}\label{sec:tv}

We prove Theorem~\ref{thm:tv}.  Fix $t>0$ and a set $A$ with $\emptyset\ne A\ne V$, let
$a=\pi(A)$ and $b=1-a$, and let
\[
 g(y)=P_t(y,A)=a+\sum_jc_jq_jf_j(y)
\]
with $c_j$ as in \eqref{eq:A}, so that $\sum_jc_j^2=ab$.  Since $d(t)$ is the largest value of
$P_t(x,A)-\pi(A)$ over all $x$ and $A$, we have to bound $m=\max g-a$.  We may assume that
$m>0$.  We write $\E_\pi[f]=\sum_y\pi_yf(y)$ for functions $f$ on $V$.

\subsection{Large times}

By \eqref{eq:A} and the Cauchy--Schwarz inequality,
$(P_t(x,A)-\pi(A))^2\le\frac14\sum_jq_j^2f_j(x)^2=\frac14\bigl(P_{2t}(x,x)/\pi_x-1\bigr)$, so
\begin{equation}\label{eq:L2}
 d(t)\le\tfrac12\sqrt{u(2t)} .
\end{equation}
For $t\ge M/2$ this and \eqref{eq:uM} give \eqref{eq:dM}.  For $t\ge h/2$ this and
\eqref{eq:uh} give $d(t)\le\frac12e^{-2t/h}$, which is \eqref{eq:dh}, with $p=\frac12$.

\subsection{The commute time}\label{sec:dT}

Let $m'=a-\min g$.  Then
\begin{equation}\label{eq:three}
 (m+m')^2\le T\sum_jc_j^2q_j^2\lambda_j,\qquad
 mm'\ge\sum_jc_j^2q_j^2,\qquad
 bm'\ge\sum_jc_j^2q_j .
\end{equation}
The first inequality follows from the Cauchy--Schwarz inequality and \eqref{eq:hit}, applied
to states where $g$ is largest and smallest.  The second is
$\E_\pi[(a+m-g)(g-a+m')]\ge0$.  For the third,
$\sum_jc_j^2q_j=\E_\pi[\one_A(g-a)]=\E_\pi[(1-\one_A)(a-g)]\le bm'$.

We show that the three sums can be replaced by those for a single eigenvalue.  The numbers
$c_j^2/(ab)$ have the sum $1$.  Let $\alpha_1$ and $\alpha_2$ be the averages of $q_j$ and of
$q_j^2$ with these weights, and put
\[
 q=\frac{\alpha_2}{\alpha_1},\qquad a'=\frac{a\,\alpha_1^2}{\alpha_2}\le a .
\]
Then $q$ lies between the smallest and the largest of the $q_j$, so by Lemma~\ref{lem:gap} we
have $q=e^{-\lambda t}$ with $\lambda\ge4/T$.  We claim that
\begin{equation}\label{eq:one}
 \sum_jc_j^2q_j=a'bq,\qquad\sum_jc_j^2q_j^2=a'bq^2,\qquad
 \sum_jc_j^2q_j^2\lambda_j\le a'bq^2\lambda .
\end{equation}
The first two are clear.  For the third let $r(v)=v\ln\frac1v$.  This function is concave on
$(0,1]$, and $\lambda_j=\frac1t\ln\frac1{q_j}$, so by Jensen's inequality with the weights
$c_j^2q_j/(ab\alpha_1)$
\[
 \sum_jc_j^2q_j^2\lambda_j=\frac1t\sum_jc_j^2q_j\,r(q_j)\le\frac{ab\alpha_1}t\,
 r\Bigl(\frac{\alpha_2}{\alpha_1}\Bigr)=ab\alpha_1q\lambda=a'bq^2\lambda .
\]

Let $w=\sqrt{\lambda T}\ge2$, and let $0<p\le\frac12$ with $p(1-p)=1/w^2$.  Put $m=\mu q$,
$m'=\mu'q$ and $\beta=\sqrt{a'b}$.  As $b=1-a\le1-a'$, we have
$\beta\le\sqrt{a'(1-a')}$, and by \eqref{eq:three} and \eqref{eq:one}
\[
 \mu+\mu'\le\beta w,\qquad\mu\mu'\ge\beta^2,\qquad\mu'\ge a' .
\]
The numbers $\beta\sqrt{(1-p)/p}$ and $\beta\sqrt{p/(1-p)}$ have the sum $\beta w$ and the
product $\beta^2$.  So the first two inequalities give $\mu\le\beta\sqrt{(1-p)/p}$, and the
first and the third give $\mu\le\beta w-a'$.  If $a'\le p$, then
$\beta\le\sqrt{p(1-p)}$ and hence $\mu\le1-p$.  If $a'>p$, then $\mu\le\psi(a')$, where
\[
 \psi(z)=w\sqrt{z(1-z)}-z,\qquad\psi(p)=1-p,\qquad
 \psi'(p)=\frac{1-2p}{2p(1-p)}-1 .
\]
The function $\psi$ is concave on $[0,1]$, and $\psi'(p)\le0$ if and only if
$p\ge p_0=1-\frac1{\sqrt2}$.  So $\mu\le1-p$ if $p\ge p_0$, and in all cases
$\mu\le\max\psi=\frac12(\sqrt{1+w^2}-1)$, as the substitution $z=\frac12(1-\cos\vartheta)$ shows.
We have proved that $m\le K(\lambda T)\,e^{-\lambda t}$ with $\lambda T\ge4$ and
\[
 K(v)=
 \begin{cases}
 1-p&\text{if }v=\frac1{p(1-p)}\text{ with }p_0\le p\le\frac12,\\[2pt]
 \frac12(\sqrt{1+v}-1)&\text{if }v>v_0=\frac1{p_0(1-p_0)}=2+2\sqrt2 .
 \end{cases}
\]
At $v_0$ both expressions are equal to $1/\sqrt2$.  For $v>v_0$ the derivative of
$\ln K(v)-vt/T$ is
\[
 \frac1{2\sqrt{1+v}\,(\sqrt{1+v}-1)}-\frac tT,
\]
which decreases in $v$ and tends to $\frac{2-\sqrt2}4-\frac tT$ as $v\to v_0$, because
$\sqrt{1+v_0}=1+\sqrt2$.  So for $t\ge\frac{2-\sqrt2}4T$ the maximum of $K(v)e^{-vt/T}$ over
$v\ge4$ is attained for some $v\le v_0$, where it has the form
$(1-p)\exp\bigl(-\frac t{p(1-p)T}\bigr)$.  This proves \eqref{eq:dT}.

\subsection{The hitting time}\label{sec:dh}

It remains to prove \eqref{eq:dh} for $(\sqrt5-2)h\le t\le\frac12h$.  Let
$\phi=\frac{\sqrt5-1}2$.  The function $p\mapsto p^2/(1-p)$ increases on $[1-\phi,\frac12]$ from
$\phi^3=\sqrt5-2$ to $\frac12$, so there is a $p$ in this interval with
\[
 \frac{p^2}{1-p}=\frac th .
\]
Let $r=1-p$, so that $\frac12\le r\le\phi$, and put $\hat q=e^{-t/(ph)}=e^{-p/r}$.  We show that
$m\le r\hat q$.

Let $x$ be a state where $g$ is largest, $\varphi_j=f_j(x)$ and
$H(y)=\E_yH_x=G(x,x)-G(y,x)\le h$.  The functions $1-\one_A$ and $a+m-g$ are nonnegative and
have the means $b$ and $m$.  Hence
\begin{align*}
 0&\le\E_\pi[(1-\one_A)(h-H)]=bh-b\,G(x,x)-\sum_j\frac{c_j\varphi_j}{\lambda_j},\\
 0&\le\E_\pi[(a+m-g)(h-H)]=mh-m\,G(x,x)-\sum_j\frac{c_jq_j\varphi_j}{\lambda_j}.
\end{align*}
Let $\sigma_1,\sigma_2\ge0$ be not both $0$, and put $\alpha=\sigma_1m+\sigma_2b$.  We multiply the second line by
$\sigma_1$ and the first by $\sigma_2$, and add both to $m=\sum_jc_jq_j\varphi_j$.  Since
$G(x,x)=\sum_j\varphi_j^2/\lambda_j$, this gives
\begin{equation}\label{eq:square}
 m\le\alpha h+\sum_j\frac{c_j\varphi_j(\lambda_jq_j-\sigma_1q_j-\sigma_2)-\alpha\varphi_j^2}{\lambda_j}
 \le\alpha h+\sum_j\frac{c_j^2(\lambda_jq_j-\sigma_1q_j-\sigma_2)^2}{4\alpha\lambda_j}.
\end{equation}
Now let
\[
 \eta=\frac{r(2r-1)}{p^2},\qquad\theta=1-\eta,\qquad
 \sigma_1=\frac\theta{(1+r)h},\qquad\sigma_2=\frac{\eta\,\hat q}{(1+r)h},\qquad
 \kappa=\frac{r\hat q}{(1+r)\sqrt{ph}} .
\]
Since $r^2+r\le1$, we have $0\le\eta\le1$.

\begin{lemma}\label{lem:form}
For every $\lambda\ge2/h$ we have
$|\lambda e^{-\lambda t}-\sigma_1e^{-\lambda t}-\sigma_2|\le2\kappa\sqrt\lambda$.
\end{lemma}

\begin{proof}
Put $\lambda=\frac{v^2}{ph}$ with $v>0$.  Then $v^2\ge2p$ and $\lambda t=v^2p/r$.  After
multiplication by $(1+r)h/\hat q$ the claim reads
\begin{equation}\label{eq:v}
 \Bigl|\Bigl(\frac{(1+r)v^2}p-\theta\Bigr)e^{-(v^2-1)p/r}-\eta\Bigr|\le\frac{2rv}p .
\end{equation}
Since $\frac{(1+r)v^2}p\ge2(1+r)>\theta$, the expression between the bars is at least $-\eta\ge-1$,
while $\frac{2rv}p\ge2r\sqrt{2/p}\ge2$.  So we only have to show that
$D(v)\,e^{-(v^2-1)p/r}\le N(v)$, where
\[
 N(v)=2rv+p\eta,\qquad D(v)=(1+r)v^2-p+p\eta .
\]
Both are positive for $v^2\ge2p$.  Let $\Phi(v)=\ln N(v)-\ln D(v)+(v^2-1)\frac pr$.  As
$N(1)=D(1)$, we have $\Phi(1)=0$.  With $p=1-r$ and $p^2\eta=r(2r-1)$ one finds
\[
 \tfrac r2\,N(v)D(v)\,\Phi'(v)=r^2D(v)-r(1+r)\,v\,N(v)+p\,v\,N(v)D(v)=(v-1)\,C(v),
\]
where
\[
 C(v)=2pr(1+r)v^3+r(1+r)v^2+r(r^2+2r-1)v+\frac{r^2(1-r-r^2)}p .
\]
For $\frac12\le r\le\phi$ all coefficients of $C$ are nonnegative.  So $\Phi$ is smallest at
$v=1$, and $\Phi\ge0$.
\end{proof}

By \eqref{eq:square}, Lemma~\ref{lem:form} and $\sum_jc_j^2=ab$ we have
$m\le\alpha h+\kappa^2ab/\alpha$.  Put $m=\mu\hat q$ and $\omega=\theta\mu+\eta b$.  Then
$\alpha=\frac{\omega\hat q}{(1+r)h}$, and after multiplication by $(1+r)\omega/\hat q$ the
inequality reads
\begin{equation}\label{eq:F}
 F(\mu,b)=\omega^2-(1+r)\mu\,\omega+\frac{r^2}p\,b(1-b)\ge0 .
\end{equation}
Suppose that $\mu>r$.  We have
\[
 \frac{\partial F}{\partial\mu}=-2\theta(1+r-\theta)\mu+(2\theta-1-r)\,\eta b .
\]
This is negative whenever $\mu\ge r$ and $0<b<1$.  If $2\theta\le1+r$, this is clear, also for
$\theta=0$, where $\eta=1$.  If $2\theta>1+r$, then the first term is at most
$-(1+r)(r+\eta)r\le-\frac34(\frac12+\eta)$ and the second is at most
$(1-r)\eta\le\frac12\eta$.  Hence $F(\mu,b)<F(r,b)$.  On the other hand, the choice of $\eta$ gives
\[
 F(r,b)=-\Bigl(\frac{r^2}p-\eta^2\Bigr)(b-r)^2,\qquad
 \frac{\eta^2p}{r^2}=\frac{(2r-1)^2}{(1-r)^3}\le1 .
\]
The last inequality holds because the quotient increases in $r$ and is equal to $1$ for $r=\phi$, where
$2\phi-1=\phi^3$ and $1-\phi=\phi^2$.  So $F(\mu,b)<0$, which contradicts \eqref{eq:F}.  Therefore
$\mu\le r$, that is, $m\le(1-p)e^{-t/(ph)}$.  This proves \eqref{eq:dh}.

\subsection{Discrete time}\label{sec:disc}

Let $P$ be as in Remark~\ref{rem:disc}, with eigenvalues $1=\beta_1>\beta_2\ge\dots\ge\beta_n\ge0$,
and put $\lambda_j=1-\beta_j$.  The mean hitting times of the discrete chain solve the same
equations as those of the chain with generator $P-I$, so \eqref{eq:hit} and
Lemma~\ref{lem:gap} hold for them, and \eqref{eq:spec} holds for $P^t$ with $q_j=\beta_j^t$.
We now have
\[
 0\le q_j\le e^{-\lambda_jt},
\]
and the proofs above need no more than this.  In Section~\ref{sec:hit} and for \eqref{eq:L2} we use
$q_j\ge0$, and at the end the quantities $\lambda_jq_j$, $(h\lambda_j-1)q_j$, $\frac{1-p}pq_j$ and
$\lambda_jq_j^2$ only become larger if $q_j$ is replaced by $e^{-\lambda_jt}$.  In
Section~\ref{sec:dT} we have $\lambda_j\le\frac1t\ln\frac1{q_j}$ when $q_j>0$, so that the third
relation in \eqref{eq:one} remains true, and $q\le e^{-4t/T}$.  In Section~\ref{sec:dh} we
need \eqref{eq:v}, or rather Lemma~\ref{lem:form}, with $q_j$ in place of $e^{-\lambda t}$ for
$\lambda=\lambda_j$.  Since $\lambda_j\ge2/h>\sigma_1$,
\[
 -\sigma_2\le(\lambda_j-\sigma_1)q_j-\sigma_2\le(\lambda_j-\sigma_1)e^{-\lambda_jt}-\sigma_2
 \le2\kappa\sqrt{\lambda_j},
\]
and $\sigma_2\le2\kappa\sqrt{\lambda_j}$ by the proof of the lemma.\qed

\section{The ranges of \texorpdfstring{$t$}{t}}\label{sec:range}

We prove Theorem~\ref{thm:range} by a small change of the chains with two states.  Let
$0<p\le\frac12$ and $0<\theta<1$.  For small $\delta>0$ we consider the chain on the path
$a,b,z$ with
\[
 \pi_a=p-\delta,\quad\pi_b=\delta,\quad\pi_z=1-p,\qquad
 \pi_aQ(a,b)=\frac1\theta,\quad\pi_bQ(b,z)=\frac1{1-\theta} .
\]
As $\delta\to0$ it turns into the chain \eqref{eq:two} with $\lambda=\frac1{p(1-p)}$ and
$T=1$.  In this section $O(\delta^2)$ is meant for fixed $p$ and $\theta$, uniformly for $t$
in compact subsets of $(0,\infty)$.

\emph{Hitting times.}  On a path the mean time to go from a state $x$ to its neighbour $y$ is
the stationary mass of the side of $x$, divided by $\pi_xQ(x,y)$.  So
\[
 \E_aH_b=(p-\delta)\theta,\quad\E_bH_a=(1-p+\delta)\theta,\quad
 \E_bH_z=p(1-\theta),\quad\E_zH_b=(1-p)(1-\theta),
\]
and therefore, for small $\delta$,
\begin{equation}\label{eq:pert}
 T=1,\qquad h=\E_zH_a=1-p+\delta\theta,\qquad
 M=\E_\pi H_a=(1-p)^2+2\delta\theta(1-p)+O(\delta^2),
\end{equation}
where for the last formula we assume that $p<\frac12$.

\emph{Eigenvalues.}  An eigenfunction $f$ for $\lambda_2$ is monotone along the path.  We take
$f(a)-f(z)=1$.  Then $|f|\le1$, because $f$ has the mean $0$.  At $a$ and at $z$ the equation
$-Qf=\lambda_2f$ reads
\[
 f(a)-f(b)=\theta\lambda_2\pi_af(a),\qquad f(b)-f(z)=-(1-\theta)\lambda_2\pi_zf(z) .
\]
Since $\pi_af(a)+\delta f(b)+\pi_zf(z)=0$, we get
\[
 (1-\delta)f(a)=1-p-\delta f(b),\qquad
 \frac1{\lambda_2}=-\pi_zf(z)-\delta\theta f(b),
\]
the second by adding the two equations.  This shows first that $f(a)=1-p+O(\delta)$,
$f(z)=-p+O(\delta)$ and $\lambda_2=\lambda+O(\delta)$, then that $f(b)=1-p-\theta+O(\delta)$,
and then that
\[
 f(a)=1-p+\delta\theta+O(\delta^2),\quad f(z)=-p+\delta\theta+O(\delta^2),\quad
 \lambda_2=\lambda+\lambda^2\delta\theta(2-2p-\theta)+O(\delta^2).
\]
With $\xi=f(a)-f(b)-\theta=O(\delta)$ we have
\[
 \lambda_2\,\E_\pi[f^2]=\frac{(f(a)-f(b))^2}\theta+\frac{(f(b)-f(z))^2}{1-\theta}
 =1+\frac{\xi^2}{\theta(1-\theta)}=1+O(\delta^2).
\]
Finally, $\lambda_2+\lambda_3$ is the trace of $-Q$, which is at least
$Q(b,a)=\frac1{\theta\delta}$, and $f_3(x)^2\le1/\pi_x$.  So $\lambda_3$ contributes only
$O(\delta^2)$ to $P_t(a,z)$ and $P_t(z,z)$ in \eqref{eq:spec}, and the contribution of
$\lambda_2$ to $P_t(x,y)/\pi_y$ is $\lambda_2f(x)f(y)e^{-\lambda_2t}(1+O(\delta^2))$.  As
$f(z)^2-f(a)f(z)=-f(z)$, we obtain
\begin{align}
 1-\frac{P_t(a,z)}{\pi_z}&=e^{-\lambda t}\Bigl(1+\lambda\delta\theta
 \bigl(1-\theta-\lambda t(2-2p-\theta)\bigr)\Bigr)+O(\delta^2),\label{eq:p1}\\
 P_t(z,z)-P_t(a,z)&=e^{-\lambda t}\Bigl(1+\lambda\delta\theta
 \bigl(1-p-\theta-\lambda t(2-2p-\theta)\bigr)\Bigr)+O(\delta^2).\label{eq:p2}
\end{align}
The left side of \eqref{eq:p1} is at most $s(t)$, and $1-p$ times it is
$\pi_z-P_t(a,z)\le d(t)$.  The left side of \eqref{eq:p2} is at most $\dbar(t)$.

In each of the following cases we show that the factor of $\lambda\delta\theta$ is positive if
$\theta$ is small.  We first fix such a $\theta$ and then choose $\delta$ so small that the term
$O(\delta^2)$ does not matter.

\emph{The distances $s$ and $\dbar$.}  Let $p=\frac12$, so that $\lambda=4$, and let $t=x=xT$.
The factor of $\lambda\delta\theta$ is $(1-\theta)(1-4x)$ in \eqref{eq:p1} and
$\frac12-\theta-4x(1-\theta)$ in \eqref{eq:p2}.  The first is positive if $x<\frac14$, and the
second is positive for small $\theta$ if $x<\frac18$.

\emph{The distance $d$ and $T$.}  The function $p\mapsto(1-p)\exp(-\frac x{p(1-p)})$ is largest
on $(0,\frac12]$ where $x=\frac{p^2(1-p)}{1-2p}$.  We take this $p$ and $t=x=xT$.  Then
$\lambda t=\frac p{1-2p}$, and for $\theta\to0$ the factor of $\lambda\delta\theta$ in
\eqref{eq:p1} tends to
\[
 1-\frac{2p(1-p)}{1-2p}=\frac{2p^2-4p+1}{1-2p} .
\]
This is positive if $p<1-\frac1{\sqrt2}$, that is, if $x<\frac{2-\sqrt2}4$.

\emph{The distance $d$ and $h$ or $M$.}  Let $x<\frac12$.  The functions
$(1-p)\exp(-\frac xp)$ and $(1-p)\exp(-\frac{(1-p)x}p)$ of $p$ differ only by the factor $e^x$, and
they are largest on $(0,\frac12]$ where $x=\frac{p^2}{1-p}$.  We take this $p$.  By \eqref{eq:pert},
for $t=xh$ and for $t=xM$ we have
\[
 \lambda t=\frac xp+\lambda\delta\theta x\qquad\text{and}\qquad
 \lambda t=\frac{(1-p)x}p+2\lambda\delta\theta(1-p)x+O(\delta^2) .
\]
We insert this in \eqref{eq:p1}.  To the factor of $\lambda\delta\theta$ we have to add $-x$ and
$-2(1-p)x$.  For $\theta\to0$ the sums tend to
\[
 1-2(1-p)\frac xp-x=\frac{p^2-3p+1}{1-p}\qquad\text{and}\qquad
 1-2(1-p)\frac{(1-p)x}p-2(1-p)x=1-2p .
\]
The first is positive if $p<\frac{3-\sqrt5}2$, that is, if $x<\sqrt5-2$, and the second is
positive because $p<\frac12$.\qed

\medskip
For the separation shortly before the time $T/4$ there is a simple estimate from both sides.

\begin{proposition}\label{prop:below}
For $0<x<\frac14$ we have
\[
 \frac1{4ex}\Bigl(1-(1-4x)\exp\Bigl(-\frac{4x}{1-4x}\Bigr)\Bigr)\;\le\;\sup s(xT)
 \;\le\;\frac1{4ex},
\]
where the supremum is over all chains.
\end{proposition}

For $x=0.2$ the two bounds differ by less than $0.4$ percent, and for $x\to\frac14$ their
difference tends to $0$ faster than any power of $1-4x$.

\begin{proof}
In the proof of Theorem~\ref{thm:sep} we have seen that
$s(t)\le\frac T4\max_j\lambda_je^{-\lambda_jt}$, and this is at most $\frac T{4et}$.  For the lower
bound let $\beta=1-4x$ and take the path $a,b,z$ with $\pi_a=\pi_z=\frac{1-\beta}2$,
$\pi_b=\beta$ and $\pi_aQ(a,b)=\pi_bQ(b,z)=2$, so that $T=1$.  The functions with the values
$(1,0,-1)$ and $(\beta,\beta-1,\beta)$ at $a,b,z$ are eigenfunctions with the eigenvalues
$\frac4{1-\beta}$ and $\frac4{\beta(1-\beta)}$ of $-Q$, and the means of their squares are $1-\beta$ and
$\beta(1-\beta)$.  By \eqref{eq:spec}
\[
 1-\frac{P_x(a,z)}{\pi_z}=\frac1{1-\beta}\exp\Bigl(-\frac{4x}{1-\beta}\Bigr)
 -\frac\beta{1-\beta}\exp\Bigl(-\frac{4x}{\beta(1-\beta)}\Bigr)
 =\frac1{4x}\bigl(e^{-1}-\beta e^{-1/\beta}\bigr),
\]
and this is the lower bound.
\end{proof}

\section*{Computations}

As a test of Theorem~\ref{thm:main} we compared the two sides of the first inequality in
\eqref{eq:main} in arithmetic with $50$ digits for $9{,}955$ random reversible chains with $2$ to
$6$ states, each at five times.  With $c=t_4/4$, the largest value of $\dbar(c\tau_0)$ was $0.36787936$, for a chain with
five states, and $1/e=0.36787944\ldots$.  We also let a program climb towards large values of
$s(x\tau_0)$ and $\dbar(x\tau_0)$ for chains with $3$ to $5$ states and four values of $x$; it
tried about $140{,}000$ chains and came within $10^{-4}$ of the bound each time.  The formulas in
the proofs of Lemmas~\ref{lem:MW} and~\ref{lem:T} were compared with numerical values in arithmetic
with $40$ or more digits, for about $1{,}600$ and $1{,}200$ random cases.

For Theorems~\ref{thm:unif}, \ref{thm:sep} and~\ref{thm:tv} we computed the ratio of the two sides,
again with a program that climbs towards large ratios, for more than three million chains with $2$
to $6$ states and several times each.  The largest ratios were $1.000000$, up to rounding errors,
and none was larger.  In discrete time we tried $2.7$ million pairs of a matrix $P$ with
nonnegative eigenvalues and a time $t$.  The algebra in Section~\ref{sec:dh} was also checked with a
computer algebra system, and the expansions in Section~\ref{sec:range} were compared with the
exact values for $25$ chains in arithmetic with $60$ digits.  The proofs do not depend on these
tests.

\section*{Formal proofs}

All theorems, corollaries and propositions of this paper have also been proved in the proof
assistant Lean~4 with its library Mathlib, for chains in continuous time.  So have the
formulas~\eqref{eq:two}, the statement after Theorem~\ref{thm:tv} that every bound is an equality for a
chain with two states, and all lemmas except Lemma~\ref{lem:cross}, which the formal proofs do not
need.  The formal statements are about the random processes themselves: the hitting times are those
of the paths of the chain, and it is proved that $e^{tQ}$ gives the law of the chain at time~$t$.
The statements were translated into Lean twice, independently, and both versions are proved.  No
axioms are used beyond the three standard ones of Lean, and a second, independent checker (nanoda)
has accepted the proofs.  They build on the formal proofs for \cite{Loe}.  The files, and the programs
for the tests described above, are at
\href{https://github.com/ZackaryLoevseth/mixing-hitting-lean}{github.com/ZackaryLoevseth/mixing-hitting-lean}.
Everything else is not formalized, in particular the results in discrete time (Remark~\ref{rem:disc} and
Section~\ref{sec:disc}), the observation after Theorem~\ref{thm:main} that the suprema are in general
not attained, the formulas after Theorem~\ref{thm:unif}, what Table~\ref{tab} adds to the theorems, the
other remarks, and the decimals, except that $1.0879981719<t_4/4<1.0879981720$.

\section*{Use of AI tools}

I designed the AI orchestration, including the instructions and verification steps used throughout
the research.  Anthropic's Claude found the results and the proofs, except for
Proposition~\ref{prop:below}, which OpenAI's GPT found, and wrote the text and the programs.  GPT and
Google's Gemini each checked the proofs of all theorems and recomputed the constants with programs of
their own, and GPT pointed out the papers \cite{AHT} and \cite{LSS}.  Gemini also reviewed the
introduction and what it says about \cite{VV}, in a copy with two deliberate errors, and found both.  GPT also wrote the formal proofs
in Lean, except that of Lemma~\ref{lem:MW}, which is Claude's.  The two translations of the statements
into Lean are by two GPT models.  Claude compared both with the paper and checked the formal proofs on
another machine.

\end{document}